\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Directed Buchstab Quadrature for a Factor-Restricted Goldbach Sieve},pdfauthor={pulin shi}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Li}{Li}

\newcommand{\one}{\mathbf{1}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\guard}{b_0}

\begin{document}
\title[Directed Buchstab Quadrature]{Directed Buchstab Quadrature for a\protect\\ Factor-Restricted Goldbach Sieve}
\author[pulin shi]{pulin shi}
\date{December 7, 2026. Version 0.6.}

\begin{abstract}
We derive directed bounds for moving cutoffs in a Buchstab expansion. Two rational computations on the frozen sieve receipts give a margin above $5.17\cdot10^{-7}$ at $b=0.69979759$. The corresponding Goldbach representation bound remains conditional on a fixed-residue sieve comparison.
\end{abstract}
\maketitle

\section{The counting problem and the numerical result}

For an even integer $N$, let $D_b(N)$ count the distinct primes $p$ for which
\[
   N=p+rq,\qquad p,q\ \text{prime},\quad
   r=1\ \text{or }r\ \text{prime},\qquad r\le q^b.
\]
We use $2/3\le b\le 1$ and write $L=\log N$. The normalization is
\[
 H_N=\frac{C_NN}{L^2},\qquad
 C_N=\prod_{\substack{\ell>2\\\ell\ {\rm prime}}}
       \left(1-\frac{1}{(\ell-1)^2}\right)
       \prod_{\substack{\ell\mid N,\ \ell>2\\\ell\ {\rm prime}}}
       \frac{\ell-1}{\ell-2}.
\]
In the notation $1+\alpha$ one has $\alpha=1+b$.
Guo, Li, Luo, Shen and Yan give $D_{0.699998}(N)>0$ for
$N\ge E_7(14000)$ in \cite[Theorem~3.12]{GuoEtAl}, where $E_1(t)=10^t$
and $E_{j+1}(t)=10^{E_j(t)}$. Their Section~2.4 and Table~2 provide the
public benchmark. Table~\ref{tab:rows} gives the R5 row values.

\begin{proposition}[R5 arithmetic]\label{prop:arithmetic}
Let
\begin{equation}\label{eq:constants}
  \begin{gathered}
  \guard=0.69979759\quad\text{(exact)},\qquad
  K_5=\frac{207297647823}{31250000000},\\
  A_5=\frac{12431637684980265136324658322304139182081}
             {525\cdot 10^{37}}.
  \end{gathered}
\end{equation}
The exact replay yields the fractions in \eqref{eq:constants}.
Their relevant decimal expansions are
\[
 \begin{gathered}
 A_5=2.36793098761528859739\ldots,\\
 K_5\log(1/\guard)=2.36793046974100306450\ldots .
 \end{gathered}
\]
The arithmetic margin satisfies
\begin{equation}\label{eq:margin}
  5.1787\cdot10^{-7}
  < A_5-K_5\log(1/\guard)
  <5.1788\cdot10^{-7}.
\end{equation}
Let $E_5=\frac{20368880161}{600000000000000}$ be the deduction already
included in $A_5$. The R5 margin with a total reserve deduction $\rho$ is
\[
 \mathcal M_5(b,\rho)=(A_5+E_5)-\rho-K_5\log(1/b).
\]
Thus \eqref{eq:margin} gives bounds on $\mathcal M_5(b_0,E_5)$. At
$b=0.69980000$, the two reserve choices give
\begin{align*}
 \mathcal M_5(b,E_5)&>2.3362\cdot10^{-5},\\
 \mathcal M_5(b,1/25000)&>1.7310\cdot10^{-5}.
\end{align*}
\end{proposition}

The expression in Proposition~\ref{prop:arithmetic} is a coefficient in
units of $H_N$. Its interpretation as a lower bound for $D_b(N)$ requires
the analytic estimates specified in Section~\ref{sec:transfer}.

\section{Buchstab subtraction on a moving boundary}\label{sec:buchstab}

For an integer $n>1$, let $P^-(n)$ denote its least prime factor, and
put $P^-(1)=\infty$. For a finitely supported weight $a(n)$ and a fixed
marked product $A$, set
\[
 S_A(z)=\sum_{A\mid n}a(n)\one_{P^-(n/A)\ge z}.
\]
The marked primes in the application are distinct. The elementary identity
below holds for a general marked product as well.

\begin{lemma}[Buchstab subtraction]\label{lem:buchstab}
If $0< h\le v$, then
\begin{equation}\label{eq:buchstab}
 S_A(N^v)=S_A(N^h)-\sum_{\substack{N^h\le p<N^v\\p\ {\rm prime}}}S_{Ap}(p).
\end{equation}
\end{lemma}

\begin{proof}
The terms present in $S_A(N^h)$ and removed from $S_A(N^v)$ have a
unique least prime factor $p$ of $n/A$ in the interval $[N^h,N^v)$.
After removing that factor, the remaining quotient has least prime factor
at least $p$. Its weight appears in exactly the indicated summand.
\end{proof}

An upper bound in \eqref{eq:buchstab} uses an upper bound for the first
term and lower bounds for the subtracted terms. A lower bound reverses
these choices. At the main-term level the logarithmic mark measure
is $\dd t/t$.

The reciprocal reference density comes from the dimension-one sieve
product. For a positive integer $M$ with $M\le N^B$, where $B$ is fixed,
define $C_M$ by the same product as $C_N$ and write
\[
 V_M(z)=\prod_{\substack{2<\ell<z\\\ell\nmid M}}
                \left(1-\frac1{\ell-1}\right),
\]
where the product runs over primes. Factor each term as
$(1-1/\ell)(1-1/(\ell-1)^2)$. Omitting the primes dividing $M$
introduces the local factors $(\ell-1)/(\ell-2)$, and omitting $\ell=2$
from the first product contributes a factor of two. Mertens' product
theorem \cite{Davenport,MertensNotes} therefore gives, for $z=N^t$ with
$t$ bounded below by a positive constant,
\[
 V_M(N^t)=\frac{C_M}{\log N}\,\frac{2e^{-\gamma}}{t}(1+o(1)).
\]
The completed products have relative tails
$O(1/z+\log M/(z\log z))$, so this normalization is uniform on such
marked ranges. The actual upper and lower sieve functions still enter
the bounds at their chosen levels. With the reference coefficient
$C=2e^{-\gamma}$, the cancellation is the algebraic identity
\begin{equation}\label{eq:cancel}
 \frac{C}{h}-\int_h^v\frac{C}{t}\frac{\dd t}{t}=\frac{C}{v}.
\end{equation}
Thus the calculation bounds the excess or deficit relative to $C/t$.
In particular, an upper bound at the third mark subtracts a certified
lower bound at the fourth mark. A further continuation reverses the
roles of upper and lower bounds. Each new cutoff is fixed on its box
before summing over the newly exposed least prime factor.

\begin{lemma}[Directed box and triangle kernels]\label{lem:kernels}
Let $0<a<b$ and let $f(t)\le U/t+V$ hold throughout $[a,b]$, with
real $U,V$ of either sign. Put $\ell=\log(b/a)$. Then
\begin{align}
 \int_a^b f(t)\frac{\dd t}{t}
   &\le U\left(\frac1a-\frac1b\right)+V\ell,\label{eq:interval}\\
 \int_a^b\int_a^v f(t)\frac{\dd t}{t}\frac{\dd v}{v}
   &\le U\left(\frac{\ell}{a}-\frac{b-a}{ab}\right)
      +\frac{V}{2}\ell^2.\label{eq:triangle}
\end{align}
\end{lemma}

\begin{proof}
Both integration measures are positive. Integrate the majorant once
in \eqref{eq:interval}. For \eqref{eq:triangle}, its inner integral is
$U(1/a-1/v)+V\log(v/a)$. The expression in \eqref{eq:triangle},
viewed as a function of the upper endpoint $b$, vanishes at $b=a$.
Its derivative is $[U(1/a-1/b)+V\log(b/a)]/b$, which proves the
formula including the coefficient $V/2$.
\end{proof}

For a positive constant majorant the last integral is half the cost of
the square. For a majorant $U/t+V$, the factor $1/2$ applies to the
constant term in \eqref{eq:triangle}; the reciprocal term is evaluated
separately. This distinction is needed when $V<0$. Two admissible
majorants for the same cell may be compared after integrating the
entire allowed region. For a lower bound one applies the lemma to $-f$.

An enclosure is called \emph{directed} when its endpoints are rounded
outward, so the lower endpoint remains a lower bound and the upper
endpoint remains an upper bound. With
$z=(b-a)/(b+a)$,
\begin{equation}\label{eq:bracket}
 0\le \ell-2z-\frac{2z^3}{3}
 \le \frac{2z^5}{5(1-z^2)}.
\end{equation}
This follows from the power series for $2\operatorname{arctanh}z$.
For the linear and quadratic terms in \eqref{eq:triangle}, the
appropriate endpoint is selected separately according to the sign of
its multiplier. In particular $\ell^2$ is increasing for $\ell\ge0$.
The sign rule applies equally to a negative constant $V$. For example,
the upper bound for $V\ell^2/2$ then uses the lower endpoint for $\ell$.
A box that extends beyond the final cutoff may be
charged in full when the chosen majorant is nonnegative on that box.

\section{The excluded angular sector}\label{sec:angle}

The angular integral in the benchmark comparison is $\log(1/b)$
\cite[\S2.2]{GuoEtAl}. The following estimate states explicitly the
absolute error in the unsieved pair mass, including for small boxes.

\begin{lemma}[Uniform prime-pair count]\label{lem:angle}
Let $Y_0=N/L^{12}$, $Y_0\le V_0<V_1\le N$ and
$J=(a_-,a_+]\subset[2/5,1/2]$. Let $M_J(V_0,V_1)$ count prime pairs
with $V_0<rq\le V_1$ and $\log r/\log(rq)\in J$. There is an absolute
constant $c_1>0$ such that, uniformly in the four endpoints,
\begin{equation}\label{eq:angle}
 M_J(V_0,V_1)=\int_{V_0}^{V_1}\frac{\dd v}{\log v}
                   \int_J\frac{\dd t}{t(1-t)}
          +O\bigl(N\exp(-c_1\sqrt L)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Put $\beta_\pm=(1-a_\pm)/a_\pm$. With $r=x$ fixed, the admissible interval
for $q$ has lower and upper endpoints
\[
 \ell(x)=\max(V_0/x,x^{\beta_+}),\qquad
 u(x)=\min(V_1/x,x^{\beta_-}).
\]
Only $V_0^{a_-}\le x\le V_1^{a_+}$ can contribute. On a nonempty section
both endpoints are at least $x$ and at most $N/x$. The unconditional prime
number theorem with the de la Vall\'ee Poussin error \cite{dVP},
\[
 \pi(y)=\Li(y)+O\bigl(y\exp(-c\sqrt{\log y})\bigr),
\]
replaces the inner count by
\[
  F(x)=[\Li(u(x))-\Li(\ell(x))]_+
\]
with error $O((N/x)\exp(-c_2\sqrt L)+1)$. The integer harmonic sum and the
bound $x\le\sqrt N$ give a total of $O(NL\exp(-c_2\sqrt L)+\sqrt N)$,
which has the form of the error in \eqref{eq:angle} after decreasing $c_1$.

On each differentiable part where $F>0$, the endpoints are powers
of $x$ or constants divided by $x$. Hence
$F(x)\ll N/(xL)$ and $|F'(x)|\ll N/(x^2L)$ uniformly. The function is
continuous and piecewise differentiable. Integrating by parts against
$\pi(x)-\Li(x)$ therefore replaces $\sum_r F(r)$ by
$\int F(x)\dd x/\log x$ with error $O(N\exp(-c_1\sqrt L))$.
Finally set $v=rq$ and $t=\log r/\log v$. Then
\[
 \frac{\dd r\,\dd q}{\log r\,\log q}
 =\frac{\dd v\,\dd t}{(\log v)t(1-t)},
\]
giving the stated integral.
\end{proof}

The estimate is absolute. The main term is
$\asymp (V_1-V_0)|J|/L$ uniformly in the stated range. In particular,
for fixed nonnegative $B_1,B_2$ the relative error is
$O(L^{1+B_1+B_2}\exp(-c_1\sqrt L))$ on boxes with
$V_1-V_0\ge N/L^{B_1}$ and $|J|\ge L^{-B_2}$. For smaller boxes the
main term can be comparable to the absolute error. For $q^b<r\le q$ the
angle is $b/(1+b)<t\le1/2$. Products up to $Y_0$ contribute at most
$Y_0$ pairs, since each product has at most one ordered factorization
with $r\le q$ into two primes. It follows that the full unsieved pair
count is
\begin{equation}\label{eq:pairmass}
  \#\{(r,q):r,q\ {\rm prime},\ q^b<r\le q,\ rq\le N\}
     =\frac{N}{L}\log(1/b)+O(N/L^2).
\end{equation}

\section{Parameters and exact replay}\label{sec:arithmetic}

The public supplement supplies the baseline signed comparison and its
input cells. R4 denotes the preceding internal computation, including
the added same-band diagonal integrals. R5 denotes the updated data set
used here. A stored row record contains its mesh parameters and an
integer encoding of its integrated lower bound. The replay recomputes
arithmetic from these records. A \emph{row lower bound} is a
numerical bound for the main-term integral attached to one signed-sieve
row, prior to the fixed-residue transfer. The replay takes the largest
available lower bound for each positive row. In particular, different
meshes over a shared integration domain enter as alternatives. Some R5
rows use finer grids in the direct third-mark expansion. Others use
fourth- and fifth-mark continuations with \eqref{eq:interval} and
\eqref{eq:triangle}. The final coefficients are stored as integers in
fixed units and checked against the weight bound $18$ on the good patterns.

\begin{table}[htbp]
\centering
\caption{Frozen R5 parameters. $K_5$ multiplies $\log(1/b)$. The reference coefficient $K_{\rm ref}$ enters the positive-part calculation.}\label{tab:parameters}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Parameter & Setting \\
\midrule
Initial roughness exponent & $100/1149$ \\
Candidate parameter $b_0$ & $0.69979759$ \\
Upper price $K_5$ for excluded pairs & $6.633524730336$ \\
Reference coefficient $K_{\rm ref}$ & $6.633834718896$ \\
Candidate coefficients and nonzero coefficients & $546$ and $195$ \\
Coefficient denominator & $10^7$ \\
Good patterns and angular patterns & $350$ and $32{,}044$ \\
Grid scale and local sieve-function scale & $10^{-6}$ and $10^{-10}$ \\
Logarithm scale and row quotation scale & $10^{-12}$ and $10^{-14}$ \\
Logarithm series length in endpoint replay & $24$ odd terms \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{Updated double-marked quotations selected in R5.}\label{tab:rows}
\small
\begin{tabular}{@{}crrr@{}}
\toprule
Band pair & Mesh widths $(h,d_v,d_q)$ & $10^7 w_{ij}$ & $10^{14}L^{(5)}_{ij}$ \\
\midrule
$(0,1)$ & $(40,30,260)$   & $108190371$ & $31152494924594$ \\
$(0,2)$ & $(30,24,260)$   & $101087881$ & $28393659709710$ \\
$(1,1)$ & $(30,24,260)$   & $99770212$  & $10689373243510$ \\
$(1,2)$ & $(27,22,260)$   & $92667722$  & $19464453696338$ \\
$(1,6)$ & $(230,150,330)$ & $62297998$  & $15243977767510$ \\
$(2,2)$ & $(18,16,260)$   & $85565232$  & $8839111496774$ \\
$(4,5)$ & $(220,165,360)$ & $36284153$  & $6837275072787$ \\
$(4,6)$ & $(200,130,280)$ & $28522828$  & $6761941191086$ \\
$(5,5)$ & $(220,165,360)$ & $40348433$  & $5097139596890$ \\
$(6,6)$ & $(200,130,280)$ & $24825783$  & $4639572059575$ \\
\bottomrule
\end{tabular}
\end{table}

The band index begins at zero and refers to the intervals for
$\log_N p$. The pairs in Table~\ref{tab:rows} use the band edges listed
in Table~\ref{tab:bands}. The mesh widths are in units of $10^{-6}$ and
refer respectively to the parent cell, third mark, and fourth mark.
For a direct third-mark row the fourth-mark width is a stored parameter.
Here $w_{ij}$ denotes the coefficient of the indicated fine row, and
$L^{(5)}_{ij}$ is its complete lower quotation in units of $H_N$.

\begin{table}[htbp]
\centering
\caption{Band edges before inward grid clipping.}\label{tab:bands}
\small
\begin{tabular}{@{}c ll@{}}
\toprule
Band & Lower edge & Upper edge \\
\midrule
$0$ & $100/1149$ & $0.105$ \\
$1$ & $0.105$ & $0.1195$ \\
$2$ & $0.1195$ & $0.1345$ \\
$4$ & $0.14275$ & $0.15175$ \\
$5$ & $0.15175$ & $0.16675$ \\
$6$ & $0.16675$ & $0.18375$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Verification of Proposition~\ref{prop:arithmetic}]
Let $R$ be the signed root sum, $P$ the upper charge for the positive
part on the unwanted patterns, and $M$ the total charge for the marked
subintervals. The replay computes $A_5=(R-P-M)/18-E_5$, where $E_5$ is the
following reserve. Write $W_{\rm abs}$ for the sum of absolute
coefficients after expansion: each coarse row replaced by $m$ component
rows adds $(m-1)$ copies of its coefficient to the sum, the distinguished
difference of two roots is counted twice, and the subinterval weights are
included. The reserve is
\begin{equation}\label{eq:reserve}
  E_5=21\cdot10^{-6}+\frac{3\cdot10^{-7}}{18}W_{\rm abs}.
\end{equation}
The R5 expanded coefficient sum is $W_{\rm abs}=776.8880161$.
The intermediate normalized values are
\begin{align*}
 \frac{R-P-M}{18}&=2.36796493574889026406\ldots,\\
 E_5&=\frac{20368880161}{600000000000000}=0.00003394813360166666\ldots.
\end{align*}
The exact difference is $A_5$. The reference coefficient $K_{\rm ref}$
in Table~\ref{tab:parameters} is an input to the calculation of $P$.
The coefficient of the final angular subtraction is $K_5$, already
expressed in units of $H_N$. The angular-budget
release considered in an earlier comparison is excluded. An independent
arithmetic program reconstructs $R,P,M$ from the frozen input files,
checks all ten meshes, coefficients, and row values in Table~\ref{tab:rows},
and recombines the excluded-pair price from the integer receipts. Its
root sum and charges begin with the following decimal digits:
\begin{gather*}
 R=94.37974179033\ldots,\qquad P=50.54299202362\ldots,\\
 M=1.21338092323\ldots .
\end{gather*}
For the excluded pairs the outward projection is
\begin{gather*}
 \kappa=\frac{6633524066983441}{10^{15}},\\
 K_5=10^{-12}\left\lceil 10^{12}
    \left(\frac{(1+10^{-99})\kappa}{1-10^{-7}}+3\cdot10^{-90}\right)
       \right\rceil=6.633524730336.
\end{gather*}
The exact components are supplied with the code. This check uses
the stored quadrature data as inputs and does not regenerate the
integrals. The eight rows of Table~2 in \cite{GuoEtAl} were cross-checked
against the public supplement and kept distinct from the R5 rows.

For the endpoint calculation put $z=(1-b)/(1+b)$. The two rational numbers
\[
 S_{24}(z)=2\sum_{j=0}^{23}\frac{z^{2j+1}}{2j+1},\qquad
 S_{24}(z)+\frac{2z^{49}}{49(1-z^2)}
\]
enclose $\log(1/b)$ from below and above. Multiplication by $K_5$ and
subtraction in the opposite order give two rational bounds on the
margin. Substitution of $b=\guard$ and $b=6998/10^4$ yields the stated
inequalities. Relative to the conservative R4 replay, the coefficient
in front of the excluded-pair subtraction increases by approximately
$3.08976\cdot10^{-5}$. The same computation gives a deficit of approximately
$0.00756431$ at $b=0.6990$ in units of $H_N$. The independent program
checks the same margin with the separate expansion
\[
 \log(1/b)=\sum_{n=1}^{72}\frac{(1-b)^n}{n}+R_{72},\qquad
 0<R_{72}<\frac{(1-b)^{73}}{73b}.
\]
\end{proof}

\begin{remark}[Comparison at a common reserve]\label{rem:reserve-comparison}
The proof of \cite[Theorem~3.12]{GuoEtAl} uses a fixed deduction of
$1/25000$. To use that deduction with the R5 sieve data, keep $R$, $P$,
$M$, and $K_5$ fixed. The change from the R5 margin is
\[
 \begin{aligned}
 \mathcal M_5(b,1/25000)
  &=\mathcal M_5(b,E_5)-\left(\frac{1}{25000}-E_5\right),\\
 \frac{1}{25000}-E_5&=\frac{3631119839}{600000000000000}.
 \end{aligned}
\]
This gives $-5.53399\ldots\cdot10^{-6}$ at $b_0$ and
$+1.73108\ldots\cdot10^{-5}$ at $b=0.6998$. At the latter parameter,
the coefficients from the public proof, with the same deduction, give
$-0.00187324\ldots$. The sign change at $0.6998$ comes from the updated
signed sieve calculation and angular coefficient at a common reserve.
The positive margin at $b_0$ uses the smaller R5 deduction.

Both parameters are smaller than $0.699998$ and hence impose a stricter
restriction on $r$ for each $q$. The comparison is numerical. A theorem
at either candidate requires the fixed-residue transfer in
Section~\ref{sec:transfer}, including verification that the claimed
reserve covers the errors for the new sieve weights.
\end{remark}

\section{What the fixed-residue transfer must establish}\label{sec:transfer}

For a prime-product region $\mathcal R$ and a sieve coefficient
$\lambda_{\mathcal R}(d)$, the discrepancy for a fixed even $N$ has the form
\begin{equation}\label{eq:discrepancy}
 \sum_{(d,N)=1}\lambda_{\mathcal R}(d)
 \sum_{(r,q)\in\mathcal R}
 \left(\one_{rq\equiv N\bmod d}
       -\frac{\one_{(rq,d)=1}}{\varphi(d)}\right).
\end{equation}
The unweighted mass in Lemma~\ref{lem:angle} is one input to the principal
term. The comparison also requires estimating \eqref{eq:discrepancy}
for the changed weights, using the same coefficient in the two terms.
This entails verifying the factorization of each new modulus family,
the prefix and selected-complement support inequalities, its boundary
cutoffs, and the total contribution of the progression and main-term
errors. See \cite[Proposition~3.1 and Lemma~3.4]{GuoEtAl} for the form
of these requirements. The prime number theorem in Lemma~\ref{lem:angle}
controls no congruence in \eqref{eq:discrepancy}.

One auxiliary input can be verified separately and unconditionally.
It is useful to record its scope.

\begin{lemma}[Short rough sequences]\label{lem:sw}
Fix $\delta,A>0$. Let $U\ge X^\delta$, $I\subset[U,2U]$ be an interval,
$w\ge2$ be fixed on $I$, and
$a_n=g(n)\one_{n\in I}\one_{P^-(n)>w}$ with $g=1$ or $g=\mu$.
Uniformly for integers $j,k\ge1$ and $(c,j)=1$,
\[
 \sum_{\substack{n\equiv c\bmod j\\(n,k)=1}}a_n
 -\frac1{\varphi(j)}\sum_{(n,jk)=1}a_n
 \ll_{A,\delta} U\tau(k)(\log X)^{-A}.
\]
\end{lemma}

\begin{proof}
For $j>(\log X)^{2A+2}$ the discrepancy is
$O(U/j+1+U/\varphi(j))$, and $\varphi(j)\gg\sqrt j$ suffices.
Otherwise put
$y=\exp(\sqrt{\log U})$ and discard $n$ with $P^+(n)\le y$.
Write $\Psi(2U,y)$ for their count up to $2U$. Rankin's inequality gives
\[
 \Psi(2U,y)\le (2U)^\sigma\prod_{p\le y}(1-p^{-\sigma})^{-1},
 \qquad \sigma=1-\frac1{2\log y}.
\]
Here
\[
 (2U)^\sigma=2U\exp\!\left(-\frac{\log(2U)}{2\sqrt{\log U}}\right)
 \le 2U\exp(-\sqrt{\log U}/2).
\]
Since $p^{1-\sigma}\le e^{1/2}$ on the product range, its logarithm is
$O(1+\log\log y)$ by Mertens' estimate for the sum of reciprocal primes.
The Euler product thus costs at most a fixed power of $\log U$, which
is absorbed by the exponential decay in the displayed bound.

Write each remaining integer uniquely as $mp$ with $p=P^+(n)>y$.
For $g=1$ one has $p\ge P^+(m)$. For $g=\mu$ one can require
$p>P^+(m)$, since repeated primes give zero, and then
$\mu(mp)=-\mu(m)$. For each $m$ coprime to $jk$ the restrictions on $p$
form an interval, and the progression is $p\equiv c\overline m\bmod j$.
For a nonempty interval both endpoints $T$ are at least $y$ and satisfy
$\log T\ge\sqrt{\delta\log X}$. Consequently
\[
 j\le\delta^{-(2A+2)}(\log T)^{4A+4}\le(\log T)^{4A+5}
\]
once $X$ is large enough in terms of $A,\delta$. This size comparison
is elementary. The ordinary Siegel--Walfisz theorem \cite{Davenport}
applies at both endpoints with arbitrarily large fixed logarithmic
saving. Its constants may be ineffective. The sum over $m$ costs a
harmonic factor $O(\log U)$. Deleting primes dividing $k$ costs at most
$O(U\tau(k)/y)$ in total. Integers with $m$ sharing a prime with $jk$
contribute to neither side. These bounds prove the result.
\end{proof}

Lemma~\ref{lem:sw} addresses an auxiliary short-sequence condition.
The full sum \eqref{eq:discrepancy} still needs the corresponding
fixed-residue dispersion estimate and support verification.

\begin{proposition}[Conditional transfer]\label{prop:conditional}
Suppose the R5 sieve comparison, with the full reserve
\eqref{eq:reserve}, gives for every sufficiently large even $N$ the
lower bound
\[
 \frac{D_{\guard}(N)}{H_N}
 \ge A_5-K_5\log(1/\guard)-o(1).
\]
Then every sufficiently large even $N$ has a representation with
$r\le q^b$ for every $b\ge\guard$.
\end{proposition}

\begin{proof}
Proposition~\ref{prop:arithmetic} makes the right-hand side positive
for all sufficiently large $N$. The condition $r\le q^b$ weakens
as $b$ increases because $q\ge2$.
\end{proof}

The arithmetic check supplies the positive margin in this implication.
An endpoint theorem and a threshold for R5 require the analytic
verification just described.

\section*{Data availability and reproduction}

The frozen weights, grids, integer receipts, C++ kernels, Python replay,
and checksums are in the companion archive \nolinkurl{Goldbach-R5-audit.zip}. The external input is the public \texttt{sieve-170.zip}
supplement \cite{GoldbachData}, identified by SHA-256 in the archive
instructions. The arithmetic is replayed with Python 3.10 or later.
One command from the extracted audit directory is
\begin{center}
\verb|bash replay.sh /path/to/sieve-170.zip|.
\end{center}
The companion archive also records a sample row regenerated with signed
integer overflow checks enabled. The replication materials include a separate
\nolinkurl{audit_r5.py}, which reads the frozen input data and reconstructs
the arithmetic without executing the original replay code.

The offline script \nolinkurl{check_r5.py} reconstructs $A_5$ from the
exact aggregate inputs, compares the displayed constants with the
frozen replay, and encloses the margins for both reserve choices.
Both scripts require the manuscript and check its displayed constants.
The transfer requirements are stated in Section~\ref{sec:transfer}.

\section*{Acknowledgment}

The author used OpenAI's ChatGPT for computational assistance
and preparation of the manuscript.

\end{document}